\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\mathrm{d}}
\title{Recovering vacuum curvature and wall tension from a static black-hole entropy action}
\author{Lin Tao\\Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For an ideal calibrated static spherical thin shell separating a Schwarzschild exterior from a Schwarzschild--anti-de Sitter interior, we ask whether its areal radius and entropy action determine the interior vacuum curvature, wall tension, and remnant mass at known seed mass. On the ordinary positive-normal branch of the constrained Euclidean instanton, an unsquared scalar equation is strictly monotone in the curvature parameter, giving global exact identification and a uniform compact-prior inverse estimate. The action channel is Lipschitz stable when the remnant radius has a positive lower bound, but its sharp worst-case accuracy becomes square-root near complete removal. A concrete subcritical static family gives matching two-world lower bounds even with strictly positive remnants tending to zero. The result concerns the stipulated action observable, not a measured decay rate, a competing-saddle dominance theorem, or the feasibility of experimental access.
\end{abstract}

\section{Question and model}
Black-hole-seeded vacuum decay gives a specific setting in which a geometric quantity, the horizon area difference, enters an action. The thin-wall construction and its entropy action were derived by Burda, Gregory and Moss \cite{BGM15}, following related black-hole instanton work \cite{GMW14}. Here the question is inverse: if the static wall radius and the absolute action exponent were known along with the seed mass, could one distinguish the true vacuum curvature from the wall tension? In particular, is the answer stable at a zero-remnant boundary?

Fix the units and Newton constant $G>0$, and a seed mass $M_+>0$, with $r_+=2GM_+$. The exterior and interior metric functions, respectively, are
\begin{equation}
 f_+(r)=1-\frac{r_+}{r},\qquad
 f_-(r)=1-\frac{2GM_-}{r}+cr^2,\qquad
 c=\ell^{-2}>0,\quad k=4\pi G\sigma>0.                         \label{eq:f}
\end{equation}
The unknowns are the interior curvature parameter $c$ (so $\Lambda_-=-3c$), tension parameter $k$, and remnant mass $M_-\ge0$. For $M_->0$ let $r_-$ be the positive horizon radius; for $M_-=0$ set $r_-=0$, representing regular AdS without a black hole. The wall is at areal radius $R>\max(r_+,r_-)$. We use the ordinary increasing-$r$ normals, with positive Euclidean-time derivatives on both sides, and the static constrained-instanton action with the horizon deficit contribution as in \cite[Eqs.~(2.1)--(2.7), (2.22), (3.5)]{BGM15}. This is not the restriction to a separately smooth fixed-temperature bolt in each region.

Our ideal record is $(R,B)$, where $B$ is the absolute static bounce action difference. In particular, it is not the logarithm of a measured decay rate with an unknown prefactor. The data-access assumption is mathematical; no experimental observable is asserted to provide these two numbers.

\begin{theorem}[Exact inverse and compact-prior stability]\label{thm:inverse}
For fixed $G,M_+$, every legal record $(R,B)$ on the above static branch determines exactly one triple $(c,k,M_-)$. On any fixed compact legal class $\mathcal K$ with strictly positive $f_\pm(R)$ margins, there is a constant $C_{\mathcal K}$ such that for any two worlds in the class,
\begin{equation}
 |c-c'|+|k-k'|+|M_--M_-'|
 \le C_{\mathcal K}\bigl(|R-R'|+\sqrt{|B-B'|}\bigr).             \label{eq:holder}
\end{equation}
If $r_-,r_-'\ge h>0$, the action term on the right can be replaced, up to a fixed constant, by
\[
 \min\left\{\sqrt{|B-B'|},\frac{|B-B'|}{h}\right\}.
\]
Consequently deterministic coordinatewise errors $\delta_R,\delta_B$ admit compatible-world reconstruction with error at most $C_{\mathcal K}(\delta_R+\sqrt{\delta_B})$, or with the corresponding positive-$h$ improvement. Constants are taken in fixed physical units.
\end{theorem}
\begin{theorem}[Sharp action-channel seam]\label{thm:sharp}
There is a compact legal ordinary static family with fixed $G,M_+,R$ containing $r_-=0$ and nearby positive remnants, for which each target $c,k,M_-$ changes linearly in $r_-$ at the boundary, whereas the action changes quadratically. The deterministic worst-case error for each target under absolute action error $\delta_B$ is therefore of order $\sqrt{\delta_B}$ on that family. More generally, on its small segment with $r_-\ge h$, the sharp action-channel order, uniformly for sufficiently small $h,\delta_B$ with the test points in the segment, is
\begin{equation}
 \min\left\{\sqrt{\delta_B},\frac{\delta_B}{h}\right\},            \label{eq:crossover}
\end{equation}
where $h=0$ means the first term. The lower bound can use two positive remnants approaching zero. No lower bound is claimed for arbitrary priors that do not contain such a segment.
\end{theorem}

\section{True static junction and entropy action}\label{sec:junction}
Write $u=\sqrt{f_+(R)}$ and $v=\sqrt{f_-(R)}$. In each Euclidean bulk the metric has form $f\dd\tau^2+\dd r^2/f+r^2\dd\Omega^2$. For a static shell the increasing-radius unit normal is $\sqrt f\,\partial_r$. The principal angular and proper-time extrinsic curvatures are $\sqrt f/R$ and $f'/(2\sqrt f)$. The Israel pure-tension jump from the interior to the exterior is $-k$ in both directions. Hence the full static conditions are
\begin{equation}
 v-u=kR,\qquad \frac{f_-'(R)}{2v}-\frac{f_+'(R)}{2u}=k.          \label{eq:static}
\end{equation}
Here primes mean radial derivatives at fixed masses, $c$, and $k$, not derivatives along a family of static worlds. In the primary convention the moving Euclidean junction is
\[
 \sqrt{f_-(R)-\dot R^2}-\sqrt{f_+(R)-\dot R^2}=kR.
\]
If
\[
 P(r)=\frac{f_-(r)-f_+(r)-k^2r^2}{2kr},\qquad U(r)=f_+(r)-P(r)^2,
\]
then the squared radial equation is $\dot R^2=U(R)$ \cite[Eqs.~(2.4)--(2.7)]{BGM15}. The first equation of \eqref{eq:static} ensures $P(R)=u>0$ without an extraneous sign. Indeed writing $u(r)=\sqrt{f_+(r)}$, $v(r)=\sqrt{f_-(r)}$ near the static radius gives
\[
 P(r)-u(r)=\frac{(v(r)-u(r)-kr)(v(r)+u(r)+kr)}{2kr}.
\]
Thus $U'(R)=-2uv(v-u-kr)'|_{r=R}/(kR)$, so its vanishing is equivalent to the second equation of \eqref{eq:static}. The static wall is not a mere turning radius.

The action formula \cite[Eq.~(2.22)]{BGM15} includes the horizon area difference and a wall-trajectory term proportional to
\[
 \oint\bigl[(2Rf_+-R^2f_+')\dot\tau_+
          -(2Rf_--R^2f_-')\dot\tau_-\bigr]\dd\lambda .
\]
For a static wall $\dot\tau_+=1/u,\ \dot\tau_-=1/v$; its integrand is exactly
\[
 2R(u-v)+R^2(f_-'/v-f_+'/u)= -2kR^2+2kR^2=0.
\]
The action difference is therefore the established static entropy expression \cite[Eq.~(3.5)]{BGM15}:
\begin{equation}
 B=\frac{\pi}{G}(r_+^2-r_-^2),\qquad
 r_-=\sqrt{r_+^2-GB/\pi}.                                      \label{eq:entropy}
\end{equation}
The action convention includes a conical deficit if appropriate and the matched induced Euclidean circle. In the zero-remnant geometry the interior origin is regular, with time circle noncontracting. In general the formula is not valid if one simply discards the trajectory integral for a nonstatic solution. For a positive remnant the equation $f_-(r_-)=0$ gives
\begin{equation}
 2GM_-=r_-(1+cr_-^2).                                         \label{eq:mass}
\end{equation}
Since $f_-'(r)>0$ for $r>0$ when $M_->0$, there is a unique positive horizon. Formula \eqref{eq:mass} extends to the regular zero-remnant interior.

\section{The unsquared inverse}\label{sec:inverse}
Set
\[
 x=\frac{r_-}{R}\in[0,1),\quad z=cR^2>0,\quad
 u=\sqrt{1-r_+/R}.
\]
The record fixes $x,u$ by \eqref{eq:entropy}. From \eqref{eq:mass} and \eqref{eq:f},
\begin{equation}
 v^2=1-x+(1-x^3)z,\qquad
 R f_-'(R)=x+(x^3+2)z,\qquad R f_+'(R)=1-u^2 .
\end{equation}
Eliminate $k$ from \eqref{eq:static} by multiplying the radial condition by $2R$ and subtracting twice the angular condition:
\begin{equation}
 F(x,z):=\frac{3x-2+3x^3z}{\sqrt{1-x+(1-x^3)z}}
       =\frac{1-3u^2}{u}=:J(u).                               \label{eq:scalar}
\end{equation}
This scalar equation is deliberately unsquared. Its decisive property is
\begin{equation}
 \partial_z F=
 \frac{(1-x)(3x^3-x^2-x+2)/2+(3/2)x^3(1-x^3)z}
 {[1-x+(1-x^3)z]^{3/2}}>0                                    \label{eq:mono}
\end{equation}
for $0\le x<1$, $z\ge0$. Indeed
$3x^3-x^2-x+2=3x^3+(1-x)(x+2)>0$.
Thus any legal record has exactly one curvature root $z$. Recover the unknowns by
\begin{equation}
 c=\frac{z}{R^2},\qquad
 k=\frac{\sqrt{1-x+(1-x^3)z}-u}{R},\qquad
 M_-=\frac{r_-(1+cr_-^2)}{2G}.                                \label{eq:recon}
\end{equation}
A root can be found by monotone bisection on a prescribed compact range. An arbitrary record may fail legality: the square-root discriminant must be nonnegative; both horizons must be below $R$; the unsquared root must exist with $z>0$ and $v>u$; and imposed prior conditions must hold. Conversely, these equations with those strict signs satisfy both static conditions. This completes the exact uniqueness portion without spurious squared roots.

For completeness, $U(r)=1-a r^2-b/r-d/r^4$ where
$a=[(c-k^2)/(2k)]^2$, $d=[G(M_+-M_-)/k]^2$ are nonnegative and $b$ is real. At a static double root $U'(R)=0$ gives $b=2aR^3-4d/R^3$, so
\[
 U''(R)=-6a-\frac{12d}{R^6}<0.
\]
If both $a,d$ were zero the root condition would fail. This is an exact radial static-branch diagnostic; it is not a theorem about the full fluctuation operator.

\section{Uniform data error}\label{sec:stable}
Exact uniqueness on its own does not imply a uniform error law. Let $\mathcal K$ be as in Theorem~\ref{thm:inverse}. Compactness gives positive lower radius and $u$ bounds, a finite upper $z$ bound, and an upper $x$ bound strictly below one. The latter also follows from
$v^2=(1-x)[1+(1+x+x^2)z]$ and the stipulated $v^2$ margin. On the full product rectangle
$0\le x\le x_{\max}<1$, $0\le z\le z_{\max}$, formula \eqref{eq:mono} has a positive minimum $m$ and $\partial_xF$ a finite maximum in absolute value $L$. Thus for two legal solutions of \eqref{eq:scalar},
\begin{align}
 m|z-z'| &\le |J(u)-J(u')|+|F(x',z')-F(x,z')| \notag\\
         &\le C|R-R'|+L|x-x'|.                                \label{eq:secant}
\end{align}
The intermediate pairs used here need not be legal shells; they lie in an analytic rectangle on which derivative bounds hold. It follows from \eqref{eq:recon} and the same margins that the targets are uniformly Lipschitz in $(R,x,z)$. Also $|x-x'|\le C(|R-R'|+|r_--r_-'|)$. Finally \eqref{eq:entropy} gives
\begin{align}
 |r_--r_-'|^2&\le |r_-^2-r_-'^2|=\frac{G}{\pi}|B-B'|,\\
 |r_--r_-'|&=\frac{G|B-B'|}{\pi(r_-+r_-')}
 \quad (r_-+r_-'>0).                                         \label{eq:area}
\end{align}
Combining these equations proves \eqref{eq:holder} and the positive-$h$ version, uniformly including the near-diagonal regime. No connectedness of the prior is required.

For a report $(\widehat R,\widehat B)$ with bounded errors, choose any world in the compact class compatible with those coordinatewise error bounds. Such a world exists when the report comes from the stipulated model. Its record and the truth differ by at most twice the errors. Equation \eqref{eq:holder} and its refinement yield the claimed minimax upper estimates. This completes Theorem~\ref{thm:inverse}.

\section{A legal sharp seam}\label{sec:sharp}
To check whether the area square root is physically realizable within the stipulated branch, choose the same fixed seed in every world and $R=2r_+=4GM_+$. Then $u=1/\sqrt 2$, $J(u)=-1/\sqrt 2$. At $x=0$, equation \eqref{eq:scalar} reduces to $-2/\sqrt{1+z}=-1/\sqrt 2$, so
\begin{equation}
 z_0=7,\qquad v_0=2\sqrt 2,\qquad k_0R=3/\sqrt 2,\qquad
 (k_0\ell_0)^2=9/14<1.                                       \label{eq:end}
\end{equation}
This is a strictly positive subcritical tension with $f_+(R)=1/2$, $f_-(R)=8$ and a regular interior. Analyticity and \eqref{eq:mono} provide an analytic root $z(x)$ for sufficiently small $x\ge0$. Differentiate \eqref{eq:scalar} at zero, or use $v=(3x-2+3x^3z)/J(u)$, to get
\begin{equation}
 z'(0)=-23,\qquad v'(0)=-3\sqrt 2,\qquad (kR)'(0)=-3\sqrt 2.    \label{eq:deriv}
\end{equation}
For all sufficiently small $x\in[0,\varepsilon_0]$, the strict signs and subcritical margin persist, $r_-=Rx<R$, and
\[
 M_-=\frac{Rx}{2G}(1+z(x)x^2)>0 \quad(x>0).
\]
The wall has the two genuine static junction conditions already proved and the double-root radial diagnostic. For example, at $x=0$, in units $r=Ry$ the potential is
\[
 U(Ry)=1-\frac{1}{2y}
       -\left(\frac{\sqrt2}{12y^2}+\frac{5\sqrt2}{12}y\right)^2.
\]
It has both value and first derivative zero at $y=1$ and second derivative $-9/4$. Thus we have a legal static family, not two unrelated assigned entropies.

The action along this family is exactly
\[
 B(x)=B(0)-\frac{\pi R^2}{G}x^2.
\]
By \eqref{eq:deriv}, each of $c,k,M_-$ has a nonzero derivative at zero, namely $-23/R^2$, $-3\sqrt2/R$, $R/(2G)$. Take $x=0$ and
$t=(G\delta_B/(\pi R^2))^{1/2}$. The two worlds have the same $R$, and their actions differ by $\delta_B$, so both admit the same midpoint report. Any reconstruction rule incurs at least half the separation of the two targets, of order $\sqrt{\delta_B}$ for small error. If both worlds must have positive remnant, take $x=t$ and $x'=2t$ with $t=(G\delta_B/(3\pi R^2))^{1/2}$, obtaining the same lower order.

More generally, for $x_1=h/R$ set $x_2=x_1+d$, choosing
$d(2x_1+d)=G\delta_B/(\pi R^2)$. As long as $x_2\le\varepsilon_0$, the target derivatives remain bounded away from zero after shrinking $\varepsilon_0$ if necessary, and the same midpoint argument gives a lower separation proportional to
$d\asymp\min(\sqrt{\delta_B},\delta_B/h)$ in fixed units. This proves \eqref{eq:crossover}, with the upper bound from Section~\ref{sec:stable}. At a fixed small positive remnant, the linear scaling in $\delta_B$ is likewise sharp. Positive radius without a uniform positive lower bound does not suffice for a uniform Lipschitz inverse in $B$.

\section{Scope}
The entropy-action formula and the static forward instanton are established in \cite{BGM15}; our focus is the monotone exact inverse, compact secant control, and the explicit zero-remnant sharpness family. The latter is mathematical within the ordinary constrained thin-shell model, including its formal small-remnant boundary. It does not imply semiclassical validity at arbitrarily small masses, nor a negative-mode count, dominance over other bounces, a finite-temperature crossover, or a real measurement of the action. In particular, an unknown prefactor in an actual rate cannot be discarded as if the action itself had been observed. The distinct forward and inverse questions should not be conflated.

\paragraph{AI assistance.} ChatGPT extensively assisted mathematical research, proof development, drafting and checking under the author's direction. Contact: \texttt{lintao\_mailbox@163.com}; ORCID 0009-0004-1291-515X. The arguments and conditions needed for the claims are included in the text.

\end{document}